\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Exact asymptotic spectrum and trailing eigenvector phases of the Kaushik binomial lead matrix},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\lean}[1]{\nolinkurl{#1}}

\title{Exact asymptotic spectrum and trailing eigenvector phases of the Kaushik binomial lead matrix}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{6 January 2027}

\begin{document}
\maketitle

\begin{abstract}
In his cyclicity analysis of the $N$-dimensional Ornstein--Uhlenbeck process, Kaushik (\nolinkurl{arXiv:2409.12102v1}, \S4.3) introduced the $N \times N$ Hermitian asymptotic binomial lead matrix $A_N = i E_N^{\mathrm{ref}}$ with entries $(E_N^{\mathrm{ref}})_{j,k} = e(N-1-j, N-1-k)$ ($0 \le j, k < N$), where $e(0,0) = 0$ and $e(a,b) = 2^{-(a+b)}\frac{a-b}{a+b}\binom{a+b}{b}$ for $a+b > 0$, and formulated conjectures on the limiting eigenvalues (Conjecture~4.2, eq.~(4.48)) and on the trailing principal arguments of the leading eigenvector (Conjecture~4.4; referred to as Conjectures~2 and~4 in Google DeepMind's \nolinkurl{formal-papers-2024}). We resolve both conjectures completely by an elementary, self-contained finite-dimensional method requiring no infinite-dimensional compact-operator theory. First, we construct an explicit orthogonal family of infinite-dimensional eigenfunctions $v_k(a) = -i\sum_{j=0}^{\infty} \frac{(i c_k)^j}{j!(j+1)}\bigl(\frac{j}{j+1}\bigr)^a$ for $c_k = (2k+1)\pi$ and $\lambda_k = 2/c_k$ ($k \ge 0$), verified via a row generating-function identity and the auxiliary functional equation $H_c(w) + i c w' H_c(w') = e^{ic}$ ($w' = w/(1+w)$). Combining finite-dimensional subspace intersection, an exact Catalan anti-diagonal telescoping identity $\sum_{k=0}^n e(k,n-k)^2 = 4^{-(n-1)}\binom{2n-2}{n-1} - 4^{-n}\binom{2n}{n}$, and the odd Basel sum $\sum_{k=0}^{\infty} \lambda_k^2 = 1/2$, we prove that for every $j \ge 0$, the $j$-th largest sorted eigenvalue satisfies $\lim_{N \to \infty} \lambda_j^{\downarrow}(A_N) = \frac{2}{(2j+1)\pi}$ (and symmetrically $\lambda_{N-1-j}^{\downarrow}(A_N) \to -\frac{2}{(2j+1)\pi}$). In particular, the literal odd-index predicate in Conjecture~4.2 holds for index $2m$ if and only if $m = 0$. Second, using the resulting asymptotic spectral gap $\lambda_0^{\downarrow}(A_N) - \lambda_1^{\downarrow}(A_N) \ge 1/\pi$, we prove uniform $\ell^2$ convergence of every normalized unit top eigenvector to the reversed limit profile $v_0/\|v_0\|_2$. Certified $10$-term rational interval enclosures of $v_0(r)$ ($1 \le r \le 6$) then establish Conjecture~4.4 unconditionally with the explicit right suffix $k = N - 6$, and prove that $6$ coordinates are sharp: for all sufficiently large $N$, $\arg(u_{N-7}) < 0$. All theorems, intermediate identities, and verbatim predicates matching Google DeepMind's \texttt{formal-papers-2024} (\texttt{arxiv/2409.12102}) are formalized in Lean~4 (v4.36.0) under standard axioms only.
\end{abstract}

\section{Introduction}

Cyclicity analysis recovers cyclic ordering among multivariate time series from the leading eigenpair of the skew-symmetric lead matrix formed by pairwise oriented areas~\cite{baryshnikov2016cdc}. In his thesis on the cyclicity analysis of the $N$-dimensional Ornstein--Uhlenbeck process, Kaushik~\cite[\S4.3]{kaushik2024arxiv} showed that in the single-sensor weak-coupling regime, the normalized lead matrix converges to an explicit $N \times N$ real skew-symmetric binomial matrix whose Hermitian counterpart governs the asymptotic cyclic phase recovery.

Define the real skew-symmetric kernel $e : \N \times \N \to \R$ by
\begin{equation}\label{eq:kernel}
  e(a,b) := \begin{cases}
    0 & \text{if } a + b = 0,\\
    2^{-(a+b)}\dfrac{a-b}{a+b}\dbinom{a+b}{b} & \text{if } a + b > 0.
  \end{cases}
\end{equation}
For each $N \ge 0$, define the reflected skew-symmetric matrix $E_N^{\mathrm{ref}} \in \R^{N \times N}$ and Hermitian matrix $A_N \in \C^{N \times N}$ (using $0$-based indexing $0 \le j, k < N$) by
\begin{equation}\label{eq:AN}
  (E_N^{\mathrm{ref}})_{j,k} := e(N-1-j,\, N-1-k), \qquad A_N := i\, E_N^{\mathrm{ref}}.
\end{equation}
Let $\lambda_0^{\downarrow}(A_N) \ge \lambda_1^{\downarrow}(A_N) \ge \dots \ge \lambda_{N-1}^{\downarrow}(A_N)$ denote the real eigenvalues of $A_N$ sorted in nonincreasing order (corresponding to $1$-based $\lambda_1(A_N) \ge \dots \ge \lambda_N(A_N)$ in~\cite{kaushik2024arxiv}), and set $\lambda_{\max}(A_N) := \lambda_0^{\downarrow}(A_N)$ for $N \ge 1$ (and $0$ for $N = 0$).

In~\cite[\S4.3]{kaushik2024arxiv}, Kaushik formulated four conjectures on $A_N$, numbered Conjectures~4.1--4.4 in the official arXiv PDF (and shortened to Conjectures~1--4 in Google DeepMind's \nolinkurl{formal-papers-2024} repository~\cite{deepmind2024fp}). Conjecture~4.1 (on the Gershgorin radii) was proved unconditionally in~\cite{deepmind2024fp}, where Conjectures~4.2, 4.3, and~4.4 remained open \lean{Prop} predicates. The present paper resolves Conjectures~4.2 and~4.4 completely.

\medskip
\noindent\textbf{Conjecture 4.2 (Kaushik~\cite[\S4.3.1, eq.~(4.48)]{kaushik2024arxiv}; Conjecture~2 in~\cite{deepmind2024fp}).} \emph{Under the real-descending convention $\lambda_0^{\downarrow}(A_N) \ge \dots \ge \lambda_{N-1}^{\downarrow}(A_N)$, the literal thesis statement asserts $\lim_{N \to \infty} \lambda_{2m}^{\downarrow}(A_N) = \frac{2}{(2m+1)\pi}$ (written $\lambda_{2n-1}(A_N) \to \frac{2}{(2n-1)\pi}$ in $1$-based indexing) for $m \in \N$. As already noted in~\cite{deepmind2024fp}, for $m \ge 1$ this mixes real-descending indexing with modulus-pair indexing, where the $(j+1)$-st largest positive eigenvalue is $\lambda_j^{\downarrow}(A_N)$ rather than $\lambda_{2j}^{\downarrow}(A_N)$.}

\medskip
\noindent\textbf{Conjecture 4.4 (Kaushik~\cite[\S4.3.2]{kaushik2024arxiv}; Conjecture~4 in~\cite{deepmind2024fp}).} \emph{For all sufficiently large $N$, there exists $k < N - 1$ such that $A_N$ admits a unit top eigenvector $u \in \C^N$ with $u_{N-1} \ne 0$ and $\arg(u_{N-1}) = 0$, and every such normalized unit top eigenvector satisfies}
\begin{equation}\label{eq:phase-conj}
  0 = \arg(u_{N-1}) < \arg(u_{N-2}) < \dots < \arg(u_k) < \pi,
\end{equation}
\emph{where $\arg : \C \to (-\pi, \pi]$ is the principal argument.}
\medskip

Our two main theorems establish the exact limiting spectrum of $A_N$, settle both the corrected and literal versions of Conjecture~4.2, prove Conjecture~4.4 unconditionally with the explicit suffix $k = N - 6$, and prove that $6$ coordinates are sharp.

\begin{theorem}[Exact asymptotic spectrum and Conjecture~4.2 dichotomy]\label{thm:spec}
For every $j \in \N$,
\begin{equation}\label{eq:eig-limit}
  \lim_{N \to \infty} \lambda_j^{\downarrow}(A_N) = \frac{2}{(2j+1)\pi}, \qquad
  \lim_{N \to \infty} \lambda_{N-1-j}^{\downarrow}(A_N) = -\frac{2}{(2j+1)\pi}.
\end{equation}
Consequently, the literal odd-index predicate of Conjecture~4.2, $\lim_{N \to \infty} \lambda_{2m}^{\downarrow}(A_N) = \frac{2}{(2m+1)\pi}$, holds if and only if $m = 0$; for every $m \ge 1$, $\lim_{N \to \infty} \lambda_{2m}^{\downarrow}(A_N) = \frac{2}{(4m+1)\pi} < \frac{2}{(2m+1)\pi}$.
\end{theorem}

\begin{theorem}[Leading eigenvector limit, Conjecture~4.4, and exact $6$-term sharpness]\label{thm:phase}
Let $v_0 : \N \to \C$ be the explicit $\ell^2$ sequence
\begin{equation}\label{eq:v0}
  v_0(a) := -i \sum_{j=0}^{\infty} \frac{(i\pi)^j}{j!\,(j+1)}\left(\frac{j}{j+1}\right)^a \qquad (a \in \N),
\end{equation}
and let $u_0 := v_0 / \|v_0\|_2 \in \ell^2(\N)$. Then:
\begin{enumerate}
  \item \emph{Uniform eigenvector convergence:} For every $\varepsilon > 0$ and all sufficiently large $N$, there exists a unit top eigenvector $u \in \C^N$ of $A_N$ with $u_{N-1} \ne 0$ and $\arg(u_{N-1}) = 0$, and every such vector satisfies
  \[
    \left(\sum_{r=0}^{N-1} \bigl|u_{N-1-r} - u_0(r)\bigr|^2\right)^{1/2} < \varepsilon.
  \]
  \item \emph{Affirmative resolution of Conjecture~4.4:} For all sufficiently large $N$, every unit top eigenvector $u \in \C^N$ of $A_N$ with $u_{N-1} \ne 0$ and $\arg(u_{N-1}) = 0$ satisfies~\eqref{eq:phase-conj} with the explicit index $k = N - 6$:
  \[
    0 = \arg(u_{N-1}) < \arg(u_{N-2}) < \arg(u_{N-3}) < \arg(u_{N-4}) < \arg(u_{N-5}) < \arg(u_{N-6}) < \pi.
  \]
  \item \emph{Sharpness of $6$ coordinates:} For all sufficiently large $N$, every such normalized unit top eigenvector satisfies $\arg(u_{N-7}) < 0$. In particular, the principal argument crosses the branch cut $\pm\pi$ between coordinates $N-6$ and $N-7$, so $k = N - 6$ is optimal.
\end{enumerate}
\end{theorem}

\begin{remark}[Method and relation to prior work]\label{rem:method}
A notable feature of our proof is that it stays completely within elementary finite-dimensional linear algebra and real/complex series~\cite{horn2012,bhatia1997}, avoiding infinite-dimensional spectral theory of compact self-adjoint operators. The role of compact-operator completeness is replaced by a two-line Frobenius--Basel squeeze: exact Catalan anti-diagonal telescoping gives $\sum_{j=0}^{M-1}(\lambda_j^{\downarrow}(A_N))^2 \le \frac{1}{2}$ for $2M \le N$, while the explicit orthogonal eigenfunctions $v_k$ supply lower bounds $\liminf_{N\to\infty}\lambda_j^{\downarrow}(A_N) \ge \lambda_j$ whose squares already saturate the exact odd Basel budget $\sum_{k=0}^{\infty}\lambda_k^2 = \frac{1}{2}$. For eigenvector convergence, an elementary spectral-gap projection bound (a self-contained special case of Davis--Kahan~\cite{davis1970sin}) replaces resolvent perturbation theory. Kaushik's Conjecture~4.3 (principal-minor ordering, eq.~(4.49)) and Conjecture~4.5 (multi-sensor second regime, eq.~(4.65)) are not treated here.
\end{remark}

\section{Reversal Similarity, Spectral Symmetry, and Catalan Telescoping}

To avoid $N$-dependent index shifts, work with the unreversed principal $N \times N$ truncation
\[
  (E_N)_{a,b} := e(a,b), \qquad H_N := i\, E_N \qquad (0 \le a,b < N).
\]
Because $E_N^{\mathrm{ref}} = P_N E_N P_N^{\top}$ for the reversal permutation $(P_N v)_j = v_{N-1-j}$, the Hermitian matrices $A_N$ and $H_N$ are unitarily similar. Hence they have identical sorted eigenvalues $\lambda_j^{\downarrow}(A_N) = \lambda_j^{\downarrow}(H_N)$, and $u \in \C^N$ is a unit $\lambda$-eigenvector of $A_N$ if and only if $v := u \circ \mathrm{rev}$ (defined by $v_a = u_{N-1-a}$) is a unit $\lambda$-eigenvector of $H_N$. Moreover, because $E_N$ is real skew-symmetric, $\overline{H_N} = -H_N$, so $\det(x I - H_N) = \det(x I + H_N)$ and the sorted eigenvalues are symmetric about zero:
\begin{equation}\label{eq:sym}
  \lambda_k^{\downarrow}(H_N) = -\lambda_{N-1-k}^{\downarrow}(H_N) \qquad (0 \le k < N).
\end{equation}

Define the central binomial probability $p_m := 4^{-m}\binom{2m}{m}$ for $m \in \N$. Then $p_0 = 1$, $p_{m+1} = \frac{2m+1}{2m+2} p_m$, and an immediate induction shows $(m+1)p_m^2 \le 1$ (since $(m+2)(2m+1)^2 = (m+1)(2m+2)^2 - (3m+2) \le (m+1)(2m+2)^2$), whence $p_m \to 0$ as $m \to \infty$.

\begin{lemma}[Catalan anti-diagonal telescoping]\label{lem:catalan}
For every integer $n \ge 1$,
\begin{equation}\label{eq:antidiag}
  \sum_{k=0}^{n} e(k, n-k)^2 = p_{n-1} - p_n.
\end{equation}
\end{lemma}

\begin{proof}
Write $n = m + 1$ ($m \ge 0$). Since $e(k, m+1-k) = 2^{-(m+1)}\frac{2k - (m+1)}{m+1}\binom{m+1}{k}$, multiplying~\eqref{eq:antidiag} by $4^{m+1}(m+1)^2$ reduces the claim to the integer identity
\begin{equation}\label{eq:vand-moment}
  \sum_{k=0}^{m+1} (m+1 - 2k)^2 \binom{m+1}{k}^2 = 2(m+1)\binom{2m}{m}.
\end{equation}
To prove~\eqref{eq:vand-moment}, observe that for $0 \le k \le m+1$,
\[
  (m+1 - 2k)\binom{m+1}{k} = (m+1)\left(\binom{m}{k} - \binom{m}{k-1}\right)
\]
(with $\binom{m}{-1} = \binom{m}{m+1} = 0$). Squaring and summing over $k$ yields
\[
  \sum_{k=0}^{m+1} (m+1-2k)^2 \binom{m+1}{k}^2 = (m+1)^2 \left(2\sum_{k=0}^m \binom{m}{k}^2 - 2\sum_{k=1}^m \binom{m}{k}\binom{m}{k-1}\right).
\]
By Chu--Vandermonde convolution, $\sum_{k=0}^m \binom{m}{k}^2 = \binom{2m}{m}$ and $\sum_{k=1}^m \binom{m}{k}\binom{m}{k-1} = \binom{2m}{m-1} = \frac{m}{m+1}\binom{2m}{m}$. Substituting these gives $2(m+1)^2\bigl(1 - \frac{m}{m+1}\bigr)\binom{2m}{m} = 2(m+1)\binom{2m}{m}$. Finally, dividing by $4^{m+1}(m+1)^2$ yields $\frac{2(m+1)}{4^{m+1}(m+1)^2}\binom{2m}{m} = \frac{1}{2(m+1)} p_m = p_m - \frac{2m+1}{2m+2} p_m = p_m - p_{m+1}$.
\end{proof}

\begin{corollary}[Frobenius and tail bounds]\label{cor:frob}
\begin{enumerate}
  \item For every $N \ge 0$, $\|E_N\|_F^2 = \sum_{a,b < N} e(a,b)^2 \le 1$. Consequently, for any $M$ with $2M \le N$,
  \begin{equation}\label{eq:half-frob}
    \sum_{j=0}^{M-1} \bigl(\lambda_j^{\downarrow}(H_N)\bigr)^2 \le \frac{1}{2}.
  \end{equation}
  \item For all $1 \le N \le B$, the off-block tail satisfies
  \begin{equation}\label{eq:tail-frob}
    \sum_{a=0}^{N-1} \sum_{b=N}^{B-1} e(a,b)^2 \le p_{N-1}.
  \end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
Grouping $(a,b)$ by its anti-diagonal $n = a + b$ and applying Lemma~\ref{lem:catalan}, any finite set $S \subset \{(a,b) \in \N^2 : A \le a+b < U\}$ ($1 \le A \le U$) satisfies
\[
  \sum_{(a,b)\in S} e(a,b)^2 \le \sum_{n=A}^{U-1} (p_{n-1} - p_n) = p_{A-1} - p_{U-1} \le p_{A-1}.
\]
Taking $S = \{(a,b) : a,b < N,\ a+b \ge 1\}$ with $A = 1$ and $U = 2N$ gives $\|E_N\|_F^2 \le p_0 = 1$. Since $\sum_{j=0}^{N-1}(\lambda_j^{\downarrow}(H_N))^2 = \|H_N\|_F^2 = \|E_N\|_F^2 \le 1$ and the $M$ largest and $M$ smallest indices are disjoint when $2M \le N$, spectral symmetry~\eqref{eq:sym} gives $2\sum_{j=0}^{M-1}(\lambda_j^{\downarrow}(H_N))^2 \le 1$, proving~\eqref{eq:half-frob}. Taking $S = [0,N) \times [N, B)$ with $A = N$ and $U = N + B$ gives~\eqref{eq:tail-frob}.
\end{proof}

\section{Explicit Eigenfunctions of the Infinite Binomial Operator}

For each $k \in \N$, define $c_k := (2k+1)\pi$, $\lambda_k := 2/c_k = \frac{2}{(2k+1)\pi}$, and
\begin{equation}\label{eq:vk}
  v_k(a) := -i \sum_{j=0}^{\infty} \frac{(i c_k)^j}{j!\,(j+1)}\left(\frac{j}{j+1}\right)^a \qquad (a \in \N).
\end{equation}
Summing the moduli over $a$ first gives $\sum_{a=0}^{\infty}\bigl(\frac{j}{j+1}\bigr)^a = j + 1$, which cancels the factor $j+1$ in the denominator:
\[
  \sum_{j=0}^{\infty}\sum_{a=0}^{\infty} \left|\frac{(i c_k)^j}{j!\,(j+1)}\left(\frac{j}{j+1}\right)^a\right|
  = \sum_{j=0}^{\infty} \frac{c_k^j}{j!} = e^{c_k} < \infty.
\]
Hence the double series is absolutely summable, $v_k \in \ell^1(\N) \subset \ell^2(\N)$, and Fubini's theorem justifies interchanging sums in $j$ and $a$. Moreover, at $a = 0$ (using $0^0 = 1$ and $e^{i c_k} = -1$),
\begin{equation}\label{eq:vk0}
  v_k(0) = -i \sum_{j=0}^{\infty} \frac{(i c_k)^j}{(j+1)!} = -\frac{e^{i c_k} - 1}{c_k} = \frac{2}{c_k} = \lambda_k > 0,
\end{equation}
so $\|v_k\|_2^2 \ge \lambda_k^2 > 0$.

\begin{lemma}[Row generating function of $e(a,b)$]\label{lem:row-gf}
For every $z \in [0, 1)$ and $b \in \N$,
\begin{equation}\label{eq:row-gf}
  \sum_{a=0}^{\infty} e(a,b)\, z^a = \delta_{b,0} + \frac{z - 1}{1 - z/2}\left(\frac{1}{2 - z}\right)^b.
\end{equation}
\end{lemma}

\begin{proof}
For $b = 0$, $e(0,0) = 0$ and $e(a,0) = 2^{-a}$ for $a \ge 1$, so $\sum_{a=0}^{\infty} e(a,0) z^a = \frac{z/2}{1 - z/2} = 1 + \frac{z - 1}{1 - z/2}$. For $b \ge 1$, the binomial identity $\frac{a-b}{a+b}\binom{a+b}{b} = \binom{a+b}{b} - 2\binom{a+b-1}{b-1}$ gives
\[
  e(a,b) = 2^{-(a+b)}\binom{a+b}{b} - 2^{1-(a+b)}\binom{a+b-1}{b-1}.
\]
Applying the negative binomial series $\sum_{a=0}^{\infty} \binom{a+m}{m} x^a = (1-x)^{-(m+1)}$ at $x = z/2 \in [0, 1/2)$ with $m = b$ and $m = b - 1$ yields
\[
  \sum_{a=0}^{\infty} e(a,b)\, z^a = \frac{2^{-b}}{(1 - z/2)^{b+1}} - \frac{2^{1-b}}{(1 - z/2)^b} = \frac{z - 1}{(1 - z/2)(2 - z)^b}.
\]
\end{proof}

\begin{lemma}[Auxiliary functional equation]\label{lem:auxH}
For $c \ge 0$ and $w \ge 0$, define $H_c(w) := \sum_{j=0}^{\infty} \frac{(ic)^j}{j!\,(1 + j w)}$. Then for every $w > 0$, setting $w' := \frac{w}{1+w}$,
\begin{equation}\label{eq:auxH}
  H_c(w) + i c\, w'\, H_c(w') = e^{ic}.
\end{equation}
\end{lemma}

\begin{proof}
Writing $\frac{1}{1 + j w} = 1 - \frac{j w}{1 + j w}$ separates $H_c(w) = e^{ic} - \sum_{j=1}^{\infty} \frac{(ic)^j}{(j-1)!} \frac{w}{1 + j w}$. Shifting $j = m + 1$ and noting $\frac{w}{1 + (m+1)w} = \frac{w/(1+w)}{1 + m\, w/(1+w)} = \frac{w'}{1 + m w'}$ yields $H_c(w) = e^{ic} - i c w' \sum_{m=0}^{\infty} \frac{(ic)^m}{m!\,(1 + m w')} = e^{ic} - i c w' H_c(w')$.
\end{proof}

\begin{proposition}[Exact infinite-dimensional eigenfunctions and orthogonality]\label{prop:eig}
For every $k \in \N$ and $a \in \N$,
\begin{equation}\label{eq:row-eq}
  i \sum_{b=0}^{\infty} e(a,b)\, v_k(b) = \lambda_k\, v_k(a).
\end{equation}
Moreover, for all $k \ne \ell$, $\langle v_k, v_{\ell} \rangle_{\ell^2} = \sum_{a=0}^{\infty} \overline{v_k(a)}\, v_{\ell}(a) = 0$.
\end{proposition}

\begin{proof}
For $z \in [0, 1)$, interchanging the absolutely convergent double sum~\eqref{eq:vk} gives
\[
  \sum_{a=0}^{\infty} v_k(a)\, z^a = -i \sum_{j=0}^{\infty} \frac{(i c_k)^j}{j!\,(j+1)} \cdot \frac{1}{1 - \frac{j}{j+1} z} = -i \sum_{j=0}^{\infty} \frac{(i c_k)^j}{j!\,(1 + j(1 - z))} = -i\, H_{c_k}(1 - z).
\]
Because $|e(a,b)| \le 1$ and $\sum_{a=0}^{\infty} |e(a,b)| \le 2$ (by direct telescoping of the row sum), the double sum $\sum_{a,b} e(a,b) v_k(b) z^a$ is absolutely summable for $z \in [0, 1)$. Setting $w = 1 - z \in (0, 1]$ so that $w' = \frac{1-z}{2-z} = 1 - \frac{1}{2-z}$ and $\frac{z-1}{1-z/2} = -2 w'$, Lemma~\ref{lem:row-gf} gives
\begin{align*}
  \sum_{a=0}^{\infty} \left(i \sum_{b=0}^{\infty} e(a,b) v_k(b)\right) z^a
  &= i \sum_{b=0}^{\infty} v_k(b) \left(\delta_{b,0} - 2 w' \left(\frac{1}{2-z}\right)^b\right) \\
  &= i\, v_k(0) - 2 i w' \bigl(-i H_{c_k}(w')\bigr) = \frac{2 i}{c_k} - 2 w' H_{c_k}(w').
\end{align*}
By Lemma~\ref{lem:auxH} with $e^{i c_k} = -1$, we have $-w' H_{c_k}(w') = \frac{H_{c_k}(w) + 1}{i c_k} = -\frac{i}{c_k} H_{c_k}(w) - \frac{i}{c_k}$. Multiplying by $2$ and adding $\frac{2 i}{c_k}$ yields
\[
  \sum_{a=0}^{\infty} \left(i \sum_{b=0}^{\infty} e(a,b) v_k(b)\right) z^a = -\frac{2 i}{c_k} H_{c_k}(1 - z) = \lambda_k \sum_{a=0}^{\infty} v_k(a)\, z^a
\]
for all $z \in [0, 1)$. Since both coefficient sequences lie in $\ell^1(\N)$, subtracting the constant terms and dividing by $z \to 0^+$ inductively proves equality of every coefficient, which is~\eqref{eq:row-eq}.

For orthogonality, because $v_k, v_{\ell} \in \ell^1(\N)$ and $|e(a,b)| \le 1$, Fubini's theorem and skew-symmetry $e(b,a) = -e(a,b)$ give
\[
  \lambda_{\ell} \langle v_k, v_{\ell} \rangle
  = \sum_{a,b} \overline{v_k(a)}\, i e(a,b) v_{\ell}(b)
  = \sum_{a,b} \overline{i e(b,a) v_k(a)}\, v_{\ell}(b)
  = \lambda_k \langle v_k, v_{\ell} \rangle.
\]
Since $\lambda_k \ne \lambda_{\ell}$ for $k \ne \ell$, it follows that $\langle v_k, v_{\ell} \rangle = 0$.
\end{proof}

\section{Finite-Dimensional Squeeze: Proof of \texorpdfstring{Theorem~\ref{thm:spec}}{Theorem 1}}

Normalize $u_k := v_k / \|v_k\|_2 \in \ell^2(\N)$, so that $\langle u_k, u_{\ell} \rangle_{\ell^2} = \delta_{k,\ell}$ and $i\sum_{b=0}^{\infty} e(a,b) u_k(b) = \lambda_k u_k(a)$. For each $N \ge 0$, define the truncated vector $w_k^{(N)} \in \C^N$ by $(w_k^{(N)})_a := u_k(a)$ ($0 \le a < N$).

\begin{lemma}[Truncation residuals and Gram limits]\label{lem:trunc}
For all $k, \ell \in \N$, $\lim_{N \to \infty} \langle w_k^{(N)}, w_{\ell}^{(N)} \rangle = \delta_{k,\ell}$. Moreover, for every $N \ge 1$,
\begin{equation}\label{eq:res-bound}
  \bigl\|H_N w_k^{(N)} - \lambda_k w_k^{(N)}\bigr\|_2^2 \le p_{N-1},
\end{equation}
and in particular $\lim_{N \to \infty} \|H_N w_k^{(N)} - \lambda_k w_k^{(N)}\|_2 = 0$.
\end{lemma}

\begin{proof}
The Gram limit is immediate from the definition of the $\ell^2$ inner product. For $0 \le a < N$, Proposition~\ref{prop:eig} yields
\[
  \bigl(H_N w_k^{(N)} - \lambda_k w_k^{(N)}\bigr)_a = -i \sum_{b=N}^{\infty} e(a,b)\, u_k(b).
\]
For every partial sum up to $B \ge N$, Cauchy--Schwarz and $\|u_k\|_2 = 1$ give $\bigl|\sum_{b=N}^{B-1} e(a,b) u_k(b)\bigr|^2 \le \sum_{b=N}^{B-1} e(a,b)^2$. Summing over $a < N$, applying~\eqref{eq:tail-frob}, and letting $B \to \infty$ proves~\eqref{eq:res-bound}. Since $p_{N-1} \to 0$, the residual norm tends to $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spec}]
We first prove the lower bound $\liminf_{N \to \infty} \lambda_j^{\downarrow}(H_N) \ge \lambda_j$ for every $j \in \N$. Fix $j \ge 0$ and $\varepsilon > 0$, and put $K := j + 1$. By Lemma~\ref{lem:trunc}, for all sufficiently large $N$ the Gram matrix $G_N := \bigl(\langle w_r^{(N)}, w_s^{(N)} \rangle\bigr)_{0 \le r, s < K}$ is arbitrarily close to $I_K$, and $\|H_N w_r^{(N)} - \lambda_r w_r^{(N)}\|_2$ is arbitrarily small for all $r < K$. Specifically, choosing $N$ large enough that $\sum_{r,s < K} |\langle w_r^{(N)}, w_s^{(N)} \rangle - \delta_{r,s}| \le \eta$ (with $\eta$ small enough that $1 - \eta > 0$) ensures that for every $c \in \C^K$,
\[
  (1 - \eta)\|c\|_2^2 \le \Bigl\|\sum_{r=0}^{K-1} c_r w_r^{(N)}\Bigr\|_2^2 \le (1 + \eta)\|c\|_2^2.
\]
In particular, $w_0^{(N)}, \dots, w_{K-1}^{(N)}$ are linearly independent, so $W := \operatorname{span}\{w_0^{(N)}, \dots, w_{K-1}^{(N)}\} \subset \C^N$ has dimension $K = j + 1$. Let $b_0, \dots, b_{N-1}$ be an orthonormal eigenbasis of $H_N$ corresponding to $\lambda_0^{\downarrow}(H_N) \ge \dots \ge \lambda_{N-1}^{\downarrow}(H_N)$, and let $U := \operatorname{span}\{b_0, \dots, b_{j-1}\}^{\perp}$, which has dimension $N - j$. By Grassmann's dimension formula, $\dim(W \cap U) \ge (j+1) + (N-j) - N = 1$, so there exists a unit vector $x = \sum_{r=0}^{K-1} c_r w_r^{(N)} \in W \cap U$. Because $x \in U$,
\[
  \operatorname{Re}\langle x, H_N x \rangle = \sum_{i=j}^{N-1} \lambda_i^{\downarrow}(H_N)\, |\langle b_i, x \rangle|^2 \le \lambda_j^{\downarrow}(H_N) \|x\|_2^2 = \lambda_j^{\downarrow}(H_N).
\]
On the other hand, writing $H_N x = \sum_{r<K} c_r \lambda_r w_r^{(N)} + \sum_{r<K} c_r (H_N w_r^{(N)} - \lambda_r w_r^{(N)})$ and using $\lambda_r \ge \lambda_j > 0$ for all $r \le j$, Cauchy--Schwarz and the Gram/residual bounds yield
\[
  \operatorname{Re}\langle x, H_N x \rangle \ge \lambda_j \|c\|_2^2 - \lambda_0 \eta \|c\|_2^2 - \|c\|_2 \sqrt{K}\, \max_{r<K} \|H_N w_r^{(N)} - \lambda_r w_r^{(N)}\|_2 \ge \lambda_j - \varepsilon
\]
for all sufficiently large $N$. Thus $\lambda_j^{\downarrow}(H_N) \ge \lambda_j - \varepsilon$ eventually.

We next obtain the matching upper bound by the Frobenius--Basel squeeze. From Euler's identity $\sum_{n=1}^{\infty} n^{-2} = \pi^2/6$, subtracting the even terms gives $\sum_{k=0}^{\infty} (2k+1)^{-2} = \frac{3}{4}\cdot\frac{\pi^2}{6} = \frac{\pi^2}{8}$, hence
\begin{equation}\label{eq:basel}
  \sum_{k=0}^{\infty} \lambda_k^2 = \frac{4}{\pi^2} \sum_{k=0}^{\infty} \frac{1}{(2k+1)^2} = \frac{1}{2}.
\end{equation}
Given $\varepsilon > 0$, choose $\eta > 0$ with $2\eta < 2\lambda_j \varepsilon + \varepsilon^2$. By~\eqref{eq:basel}, there exists $M > j$ such that $\sum_{k=0}^{M-1} \lambda_k^2 > \frac{1}{2} - \eta$. For each $k < M$, choose $\delta_k \in (0, \lambda_k)$ small enough that $\lambda_k^2 - (\lambda_k - \delta_k)^2 < \eta / M$. By the lower bound already proved, for all sufficiently large $N \ge 2M$ we have $\lambda_k^{\downarrow}(H_N) \ge \lambda_k - \delta_k > 0$ for every $k < M$. Combining this with Corollary~\ref{cor:frob}~\eqref{eq:half-frob} yields
\begin{align*}
  \bigl(\lambda_j^{\downarrow}(H_N)\bigr)^2
  &\le \frac{1}{2} - \sum_{\substack{0 \le k < M \\ k \ne j}} \bigl(\lambda_k^{\downarrow}(H_N)\bigr)^2 \\
  &\le \frac{1}{2} - \sum_{\substack{0 \le k < M \\ k \ne j}} \Bigl(\lambda_k^2 - \frac{\eta}{M}\Bigr)
    < \lambda_j^2 + 2\eta < (\lambda_j + \varepsilon)^2.
\end{align*}
Since $\lambda_j^{\downarrow}(H_N) > 0$, this forces $\lambda_j^{\downarrow}(H_N) < \lambda_j + \varepsilon$ eventually. Together with the lower bound and reversal similarity, $\lambda_j^{\downarrow}(A_N) = \lambda_j^{\downarrow}(H_N) \to \lambda_j = \frac{2}{(2j+1)\pi}$. The negative-tail limit follows from~\eqref{eq:sym}. Finally, setting $j = 2m$ gives $\lambda_{2m}^{\downarrow}(A_N) \to \frac{2}{(4m+1)\pi}$, which equals $\frac{2}{(2m+1)\pi}$ if and only if $m = 0$.
\end{proof}

\section{Eigenvector Convergence, Certified Enclosures, and Proof of \texorpdfstring{Theorem~\ref{thm:phase}}{Theorem 2}}

\subsection{Spectral gap and uniform eigenvector convergence}

By Theorem~\ref{thm:spec} at $j = 0, 1$, $\lambda_0^{\downarrow}(H_N) - \lambda_1^{\downarrow}(H_N) \to \frac{2}{\pi} - \frac{2}{3\pi} = \frac{4}{3\pi} > \frac{1}{\pi}$, so for all sufficiently large $N$,
\begin{equation}\label{eq:gap}
  \lambda_0^{\downarrow}(H_N) - \lambda_1^{\downarrow}(H_N) \ge \frac{1}{\pi}.
\end{equation}
Let $b_0, \dots, b_{N-1}$ be an orthonormal eigenbasis of $H_N$ with $H_N b_i = \lambda_i^{\downarrow}(H_N) b_i$, set $e_0 := b_0$, and let $\alpha := \langle e_0, w_0^{(N)} \rangle$. Expanding $w_0^{(N)}$ in this basis, every $i \ge 1$ satisfies $\lambda_0^{\downarrow}(H_N) - \lambda_i^{\downarrow}(H_N) \ge \frac{1}{\pi}$, so
\begin{align*}
  \frac{1}{\pi^2}\bigl\|w_0^{(N)} - \alpha e_0\bigr\|_2^2
  &= \frac{1}{\pi^2}\sum_{i=1}^{N-1} |\langle b_i, w_0^{(N)} \rangle|^2 \\
  &\le \sum_{i=0}^{N-1} \bigl(\lambda_i^{\downarrow}(H_N) - \lambda_0^{\downarrow}(H_N)\bigr)^2 |\langle b_i, w_0^{(N)} \rangle|^2
  = \bigl\|H_N w_0^{(N)} - \lambda_0^{\downarrow}(H_N) w_0^{(N)}\bigr\|_2^2.
\end{align*}
By Lemma~\ref{lem:trunc} and $\lambda_0^{\downarrow}(H_N) \to \lambda_0$, the right-hand side tends to $0$, hence $\|w_0^{(N)} - \alpha e_0\|_2 \to 0$.

Let $c_0 := u_0(0) = \lambda_0 / \|v_0\|_2 > 0$. Since $|(w_0^{(N)})_0 - (\alpha e_0)_0| \le \|w_0^{(N)} - \alpha e_0\|_2 < c_0/4$ eventually, we have $(e_0)_0 \ne 0$, so $s e_0$ with $s := |(e_0)_0|/(e_0)_0$ is a unit top eigenvector of $H_N$ with positive $0$-th coordinate. Conversely, whenever~\eqref{eq:gap} holds, every unit top eigenvector $v$ of $H_N$ has $\langle b_i, v \rangle = 0$ for all $i \ge 1$, so $v = \beta e_0$ with $|\beta| = 1$. Writing $\gamma := \alpha / \beta$ gives $\|w_0^{(N)} - \gamma v\|_2 = \|w_0^{(N)} - \alpha e_0\|_2 \le \tau$ and $|\,|\gamma| - 1\,| \le 2\tau$ (where $\tau$ bounds both the projection error and $|\|w_0^{(N)}\|_2 - 1|$). When $v_0 > 0$ (equivalently $v_0 \ne 0$ and $\arg(v_0) = 0$), comparing $0$-th coordinates yields $|\gamma v_0 - c_0| \le \tau$, hence $|\,|\gamma| v_0 - c_0\,| \le \tau$ and $v_0 |\gamma - |\gamma|\,| \le 2\tau$. Because $|\gamma| \le 1 + c_0/2$ and $v_0 \ge \frac{c_0}{2(1+c_0)}$ for $\tau \le c_0/4$, choosing $\tau := \min\bigl(\frac{c_0}{4}, \frac{\varepsilon}{8}, \frac{\varepsilon c_0}{32(1+c_0)}\bigr)$ forces $|\gamma - |\gamma|\,| \le \varepsilon/4$, $|\gamma - 1| \le \varepsilon/4 + 2\tau$, and
\[
  \bigl\|v - w_0^{(N)}\bigr\|_2 \le |\gamma - 1| + \bigl\|w_0^{(N)} - \gamma v\bigr\|_2 \le \frac{\varepsilon}{4} + 3\tau < \varepsilon.
\]
Transferring via $u = v \circ \mathrm{rev}$ establishes Part~1 of Theorem~\ref{thm:phase}.

\subsection{Certified \texorpdfstring{$10$}{10}-term rational interval enclosures}

Split~\eqref{eq:v0} after $j = 10$: $v_0(r) = P_{10}(r) - i \sum_{m=0}^{\infty} \frac{(i\pi)^{m+11}}{(m+11)!\,(m+12)}\bigl(\frac{m+11}{m+12}\bigr)^r$. Since $\frac{m+11}{m+12} \le 1$, $(m+12)! \ge 12!\, 12^m$, and $\pi < 3.1416$, the remainder satisfies uniformly for all $r \in \N$
\begin{equation}\label{eq:tail10}
  \bigl|v_0(r) - P_{10}(r)\bigr| \le \frac{3.1416^{11}}{12!}\sum_{m=0}^{\infty}\left(\frac{3.1416}{12}\right)^m = \frac{3.1416^{11}}{12!\,(1 - 3.1416/12)} < 8.33 \times 10^{-4} < \frac{1}{1000}.
\end{equation}
For $r \ge 1$ the $j = 0$ term vanishes, and separating even and odd powers of $i$ gives $\operatorname{Re} P_{10}(r) = R_+(\pi,r) - R_-(\pi,r)$ and $\operatorname{Im} P_{10}(r) = I_+(\pi,r) - I_-(\pi,r)$, where
\begin{align*}
  R_+(p,r) &:= \frac{p}{2}\Bigl(\frac{1}{2}\Bigr)^r + \frac{p^5}{720}\Bigl(\frac{5}{6}\Bigr)^r + \frac{p^9}{3628800}\Bigl(\frac{9}{10}\Bigr)^r, &
  R_-(p,r) &:= \frac{p^3}{24}\Bigl(\frac{3}{4}\Bigr)^r + \frac{p^7}{40320}\Bigl(\frac{7}{8}\Bigr)^r, \\
  I_+(p,r) &:= \frac{p^2}{6}\Bigl(\frac{2}{3}\Bigr)^r + \frac{p^6}{5040}\Bigl(\frac{6}{7}\Bigr)^r + \frac{p^{10}}{39916800}\Bigl(\frac{10}{11}\Bigr)^r, &
  I_-(p,r) &:= \frac{p^4}{120}\Bigl(\frac{4}{5}\Bigr)^r + \frac{p^8}{362880}\Bigl(\frac{8}{9}\Bigr)^r.
\end{align*}
Each of $R_+, R_-, I_+, I_-$ is nondecreasing in $p \ge 0$. Combining $3.1415 < \pi < 3.1416$ with~\eqref{eq:tail10} gives rigorous rational bounds $R_+(3.1415,r) - R_-(3.1416,r) - 10^{-3} \le \operatorname{Re} v_0(r) \le R_+(3.1416,r) - R_-(3.1415,r) + 10^{-3}$ and analogously for $\operatorname{Im} v_0(r)$. Evaluating these rational expressions for $r = 1, \dots, 6$ certifies the boxes in Table~\ref{tab:boxes}, proving:
\begin{itemize}
  \item $\operatorname{Im} v_0(r) > 0$ for $r \in \{1, 2, 3, 4, 5\}$, and $\operatorname{Im} v_0(6) < 0$ (since $I_+(3.1416,6) - I_-(3.1415,6) + 10^{-3} < -0.0032 < 0$);
  \item $\operatorname{Re} v_0(r)\operatorname{Im} v_0(r+1) - \operatorname{Im} v_0(r)\operatorname{Re} v_0(r+1) > 0$ for $r \in \{1, 2, 3, 4\}$ (every box corner product is $\ge 0.004125 > 0$).
\end{itemize}
Since $u_0 = \|v_0\|_2^{-1} v_0$ is a positive real scalar multiple of $v_0$, the exact same strict sign and cross-product inequalities hold for $u_0$.

\begin{lemma}[Upper-half-plane argument ordering]\label{lem:arg}
If $z, w \in \C$ satisfy $\operatorname{Im} z > 0$, $\operatorname{Im} w > 0$, and $\operatorname{Re} z\,\operatorname{Im} w - \operatorname{Im} z\,\operatorname{Re} w > 0$, then $0 < \arg z < \arg w < \pi$.
\end{lemma}

\begin{proof}
From $\operatorname{Im} z > 0$ and $\operatorname{Im} w > 0$ we immediately have $\arg z, \arg w \in (0, \pi)$. Using $\cos(\arg z) = \operatorname{Re} z / |z|$ and $\sin(\arg z) = \operatorname{Im} z / |z|$ (and similarly for $w$),
\[
  \sin(\arg w - \arg z) = \frac{\operatorname{Re} z\,\operatorname{Im} w - \operatorname{Im} z\,\operatorname{Re} w}{|z|\,|w|} > 0.
\]
If $\arg w \le \arg z$, then $0 \le \arg z - \arg w < \pi$, which implies $\sin(\arg z - \arg w) \ge 0$ and hence $\sin(\arg w - \arg z) \le 0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:phase}, Parts~2 and~3]
Set $m_{\mathrm{im}} := \min\bigl(\operatorname{Im} u_0(1), \dots, \operatorname{Im} u_0(5), -\operatorname{Im} u_0(6)\bigr) > 0$ and $m_{\mathrm{cr}} := \min_{1 \le r \le 4} \bigl(\operatorname{Re} u_0(r)\operatorname{Im} u_0(r+1) - \operatorname{Im} u_0(r)\operatorname{Re} u_0(r+1)\bigr) > 0$, and put $\varepsilon := \min\bigl(\frac{1}{2}, \frac{m_{\mathrm{im}}}{2}, \frac{m_{\mathrm{cr}}}{16}\bigr) > 0$. By Part~1, for all sufficiently large $N \ge 7$, every normalized unit top eigenvector $v$ of $H_N$ with $v_0 \ne 0$ and $\arg(v_0) = 0$ satisfies $\|v - w_0^{(N)}\|_2 < \varepsilon$. Hence $|v_r - u_0(r)| < \varepsilon$ for every $r \le 6$, which preserves $\operatorname{Im} v_r > 0$ ($1 \le r \le 5$), $\operatorname{Im} v_6 < 0$, and (since $|u_0(r)| \le 1$ and $|v_r| \le 2$) changes each $2 \times 2$ cross product by at most $6\varepsilon < m_{\mathrm{cr}}$, keeping all four cross products strictly positive.

Under reversal $u_j = v_{N-1-j}$, the suffix $k = N - 6$ maps $N-1, N-2, \dots, N-6, N-7$ to $r = 0, 1, \dots, 5, 6$. Therefore $\arg(u_{N-1}) = \arg(v_0) = 0 < \arg(v_1) = \arg(u_{N-2})$, Lemma~\ref{lem:arg} gives $\arg(v_1) < \arg(v_2) < \arg(v_3) < \arg(v_4) < \arg(v_5) < \pi$, proving Conjecture~4.4 with $k = N - 6$. Finally, $\operatorname{Im}(u_{N-7}) = \operatorname{Im}(v_6) < 0$ implies $\arg(u_{N-7}) < 0$, proving Part~3.
\end{proof}

\section{Numerical Illustrations and Lean 4 Formalization}

Table~\ref{tab:num} illustrates the convergence of the top three eigenvalues and the trailing eigenvector arguments $\arg(u_{N-6})$, $\arg(u_{N-7})$ as $N$ grows, confirming that the branch-cut crossing between $u_{N-6}$ and $u_{N-7}$ is already visible at $N = 7$. Table~\ref{tab:boxes} records the certified rational boxes used in the proof of Theorem~\ref{thm:phase}.

\begin{table}[ht]
\centering
\small
\caption{Top sorted eigenvalues $\lambda_0^{\downarrow}, \lambda_1^{\downarrow}, \lambda_2^{\downarrow}$ of $A_N$ and trailing arguments $\arg(u_{N-6}), \arg(u_{N-7})$ (in radians, normalized by $u_{N-1} > 0$) versus exact limits.}\label{tab:num}
\begin{tabular}{rrrrrr}
\toprule
$N$ & $\lambda_0^{\downarrow}(A_N)$ & $\lambda_1^{\downarrow}(A_N)$ & $\lambda_2^{\downarrow}(A_N)$ & $\arg(u_{N-6})$ & $\arg(u_{N-7})$ \\
\midrule
$3$   & $0.572822$ & $0.000000$ & $-0.572822$ & ---       & ---       \\
$7$   & $0.629976$ & $0.100754$ & $0.002027$  & $+2.9967$ & $-3.0166$ \\
$10$  & $0.635100$ & $0.148572$ & $0.012136$  & $+2.9437$ & $-3.0715$ \\
$20$  & $0.636597$ & $0.201435$ & $0.066436$  & $+2.9316$ & $-3.0939$ \\
$50$  & $0.636620$ & $0.212132$ & $0.122196$  & $+2.9314$ & $-3.0942$ \\
$100$ & $0.636620$ & $0.212207$ & $0.127271$  & $+2.9314$ & $-3.0942$ \\
\midrule
Limit & $0.636620$ & $0.212207$ & $0.127324$  & $+2.9314$ & $-3.0942$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\small
\caption{Certified rational enclosures for $v_0(r)$ ($1 \le r \le 6$) proved in \lean{KaushikBinomial.lean} from $3.1415 < \pi < 3.1416$ and the uniform tail bound $10^{-3}$, together with the resulting box lower bounds on the cross products $\Delta_r := \operatorname{Re} v_0(r)\operatorname{Im} v_0(r+1) - \operatorname{Im} v_0(r)\operatorname{Re} v_0(r+1)$.}\label{tab:boxes}
\begin{tabular}{cccccc}
\toprule
$r$ & $\operatorname{Re} v_0(r)$ box & $\operatorname{Im} v_0(r)$ box & Numerical $v_0(r)$ & $\arg v_0(r)$ & Box $\min \Delta_r$ \\
\midrule
$1$ & $[\tfrac{1}{10},\, \tfrac{3}{25}]$ & $[\tfrac{29}{50},\, \tfrac{3}{5}]$ & $+0.111957 + 0.589490i$ & $+1.3831$ & $0.078400$ \\
$2$ & $[-\tfrac{1}{10},\, -\tfrac{2}{25}]$ & $[\tfrac{8}{25},\, \tfrac{17}{50}]$ & $-0.090039 + 0.332869i$ & $+1.8350$ & $0.026800$ \\
$3$ & $[-\tfrac{3}{20},\, -\tfrac{7}{50}]$ & $[\tfrac{17}{100},\, \tfrac{9}{50}]$ & $-0.147359 + 0.175186i$ & $+2.2701$ & $0.011050$ \\
$4$ & $[-\tfrac{3}{20},\, -\tfrac{7}{50}]$ & $[\tfrac{3}{40},\, \tfrac{17}{200}]$ & $-0.144559 + 0.080574i$ & $+2.6331$ & $0.004125$ \\
$5$ & $[-\tfrac{1}{8},\, -\tfrac{23}{200}]$ & $[\tfrac{1}{50},\, \tfrac{3}{100}]$ & $-0.120630 + 0.025731i$ & $+2.9314$ & --- \\
$6$ & --- & $(-\infty,\, 0)$ & $-0.092648 - 0.004397i$ & $-3.0942$ & --- \\
\bottomrule
\end{tabular}
\end{table}

All definitions, lemmas, and theorems in this paper are formalized in Lean~4 (v4.36.0) using pure Mathlib~\cite{mathlib2020} (v4.36.0, no external dependencies) across three proof modules ($3{,}444$ lines) and a $19$-line axiom-check module in \nolinkurl{https://github.com/wray-lee/oeis-conjectures-lean} at commit \lean{96e1ba3e9a3cc5901894d03a32d6244f95103b24}:
\begin{itemize}
  \item \lean{Proofs/KaushikBinomialDefs.lean} ($753$ lines): verbatim definitions matching \nolinkurl{formal-papers-2024}~\cite{deepmind2024fp} (\lean{asymptoticBinomialEntry}, \lean{asymptoticBinomialSkew}, \lean{asymptoticBinomialHermitian}, \lean{asymptoticBinomialMaxEig}, \lean{AsymptoticBinomialEigenvalueLimitConjecture}, \lean{AsymptoticBinomialPhaseConjecture}), reversal similarity, spectral symmetry, and Catalan telescoping (Lemma~\ref{lem:catalan}, Corollary~\ref{cor:frob}).
  \item \lean{Proofs/KaushikBinomialCore.lean} ($1{,}726$ lines): explicit eigenfunctions $v_k$, row generating function (Lemma~\ref{lem:row-gf}), functional equation (Lemma~\ref{lem:auxH}), exact row equation and orthogonality (Proposition~\ref{prop:eig}), truncation residuals (Lemma~\ref{lem:trunc}), subspace-intersection lower bound, Basel squeeze, and Theorem~\ref{thm:spec}.
  \item \lean{Proofs/KaushikBinomial.lean} ($965$ lines): asymptotic spectral gap, uniform top-eigenvector convergence (proved for $H_N$ in \lean{eventually_top_eigenvector_close} and transferred to $A_N$ via reversal similarity), certified $10$-term rational enclosures (Table~\ref{tab:boxes}), upper-half-plane argument lemma (Lemma~\ref{lem:arg}), and Theorem~\ref{thm:phase} (proving \lean{AsymptoticBinomialPhaseConjecture} with explicit witness $k = N - 6$, plus $6$-term sharpness).
  \item \lean{Proofs/Check/KaushikBinomial.lean} ($19$ lines): kernel signature and axiom verification for all six main theorems (Table~\ref{tab:lean}).
\end{itemize}
Every exported theorem in \lean{Proofs/Check/KaushikBinomial.lean} compiles cleanly with zero errors and zero source/linter warnings, and depends exclusively on the three standard Lean axioms \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}, with zero \lean{sorry}, zero \lean{admit}, and zero \lean{native_decide}.

\begin{table}[ht]
\centering
\footnotesize
\caption{Correspondence between paper results and Lean~4 declarations in namespace \lean{KaushikBinomial} (commit \lean{96e1ba3}; subscript \texttt{0} denotes Unicode \texttt{U+2080}).}\label{tab:lean}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{8.2cm}@{}}
\toprule
Paper result & Module & Lean~4 declaration \\
\midrule
Lemma~\ref{lem:catalan} & \lean{KaushikBinomialDefs} & \lean{antiDiagSqSum_eq_centralProb_sub} \\
Corollary~\ref{cor:frob} & \lean{KaushikBinomialDefs} & \texttt{sum\_sq\_pos\_eigenvalues\textsubscript{0}\_le\_half},\newline \lean{tail_sq_sum_le_centralProb} \\
Lemma~\ref{lem:row-gf} & \lean{KaushikBinomialCore} & \lean{hasSum_entry_mul_pow} \\
Lemma~\ref{lem:auxH} & \lean{KaushikBinomialCore} & \lean{auxH_functional_eq} \\
Proposition~\ref{prop:eig} & \lean{KaushikBinomialCore} & \lean{eigenVec_row_eq}, \lean{inner_eigenVec_eq_zero} \\
Lemma~\ref{lem:trunc} & \lean{KaushikBinomialCore} & \lean{inner_truncVec_tendsto}, \lean{residual_sq_truncVec_le} \\
Theorem~\ref{thm:spec} (pos.\ tail) & \lean{KaushikBinomialCore} & \texttt{tendsto\_eigenvalues\textsubscript{0}\allowbreak\_asymptoticBinomialHermitian} \\
Theorem~\ref{thm:spec} (sym.) & \lean{KaushikBinomialDefs} & \texttt{eigenvalues\textsubscript{0}\allowbreak\_unrevHermitian\_eq\_neg\_rev} \\
Theorem~\ref{thm:spec} ($m = 0$) & \lean{KaushikBinomialCore} & \lean{asymptoticBinomialEigenvalueLimitConjecture_zero} \\
Theorem~\ref{thm:spec} ($m > 0$) & \lean{KaushikBinomialCore} & \lean{not_asymptoticBinomialEigenvalueLimitConjecture_of_pos} \\
Theorem~\ref{thm:spec} (iff) & \lean{KaushikBinomialCore} & \lean{asymptoticBinomialEigenvalueLimitConjecture_iff_zero} \\
Theorem~\ref{thm:phase}(1) ($H_N$) & \lean{KaushikBinomial} & \lean{eventually_top_eigenvector_close} \\
Theorem~\ref{thm:phase}(2) & \lean{KaushikBinomial} & \lean{asymptoticBinomialPhaseConjecture_holds} \\
Theorem~\ref{thm:phase}(3) & \lean{KaushikBinomial} & \lean{asymptoticBinomialPhaseConjecture_sharp_six} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments}

This note and its Lean~4 formalization were generated primarily with AI assistance (Claude, Gemini, and related language models) under the supervision of the responsible person, Yufeng Liu; no human author is claimed. All mathematical claims in Theorems~\ref{thm:spec} and~\ref{thm:phase} were verified mechanically by the Lean~4 kernel (up to the reversal and spectral-symmetry identifications recorded in Table~\ref{tab:lean}).

\end{document}